\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\usepackage{tikz}
\definecolor{ink}{RGB}{20,64,79}
\newcommand{\runningtitle}{Finite Bases and Critical Cores}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Finite Bases and Critical Cores of Algebra Generation},
  pdfsubject={When a critical class of the same growth rate has a finite identity basis},
  pdfkeywords={Algebra length, finite bases, critical classes, Fibonacci numbers, subshifts}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\nolinkurl{#1}}}}
\newcommand{\CC}{\mathcal C}
\newcommand{\PP}{\mathcal P}
\newcommand{\VV}{\mathcal V}
\newcommand{\UU}{\mathcal U}
\newcommand{\AAp}{\mathcal A}
\newcommand{\LL}{\mathcal L}

\newcommand{\ph}{\varphi}
\begin{document}
\title{\textbf{Finite Bases and Critical Cores\\[3pt] of Algebra Generation}}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
Consider classes of finite-dimensional algebras defined by multilinear identities
in finitely many bilinear products. We ask whether a finitely based class contains
a finitely based subclass minimal among those with the same exponential rate of
generation length. At the maximal rate over a finite field the answer is yes.
The minimal classes correspond to minimal subshifts, and finite bases correspond
to periodic orbits. For least period $p$ a basis through degree $\max\{4,2p-2\}$ suffices.
Over every field, four products and 24 cubic zero identities give a different
answer at the Fibonacci rate. The unique minimal subclass retains the exact maximum
length $F_{B+2}$ for each excess dimension $B$ and each generator dimension.
Yet it has no finite polynomial basis. Its essential multilinear degrees are
three and all odd integers $n\ge7$, with witnesses of dimension $(n+5)/2$
for the latter. At every base-two rate $1/q$ with integer $q\ge3$, we also exhibit
both a failure of finite basis inheritance and a finitely based critical class.
\end{abstract}

\noindent\textbf{Keywords.} Nonassociative algebra, generation length, finite basis,
multilinear identities, Fibonacci numbers, minimal subshift.\\
\textbf{2020 Mathematics Subject Classification.} 17A01, 17A30, 08B05, 37B10.

\section{The finite basis question}

Let a subspace $S$ generate a finite-dimensional algebra $A$. The length $L(A,S)$ is the
least number of inputs one must allow in products from $S$ to span $A$. For example,
if successive products give $e_{i+1}$ by squaring $e_i$, with all mixed basis products zero,
each extra dimension can double the required number of inputs. If instead one must
multiply $e_i$ by $e_{i-1}$, the numbers of inputs follow the Fibonacci recurrence.
We will use these two growth laws to study the following question.

\begin{quote}
If a class has a finite identity basis, can we preserve a finite basis when passing
to a minimal subclass of the same exponential growth rate?
\end{quote}

\subsection{Setting and results}
Fix a field $K$ and a finite nonempty signature of bilinear products. There is no
associativity assumption, and the signature has no constants. A word is an ordered full binary tree with product
symbols at its internal vertices. Its degree is its number of leaves. In a multilinear
identity of degree $d\ge2$, each monomial uses each of the same $d$ variables once.
Coefficients belong to $K$. We work with classes of finite-dimensional algebras defined
by sets of such identities. All subclasses and minimality assertions refer to these
\emph{multilinear identity classes}. The class generated by a family consists of all
models of its common multilinear identities.

For $\VV$ in this setting put
\begin{align*}
 \Lambda_{\VV}(N,k)&=\max\{L(A,S): A\in\VV,\ \dim A\le N,\ \dim S=k,\ \langle S\rangle=A\},\\
 M_{\VV}(B)&=\max_{k\ge1}\Lambda_{\VV}(k+B,k),\qquad
 \sigma(\VV)=\lim_{B\to\infty}\frac{\log M_{\VV}(B)}{B}.
\end{align*}
Here $\langle S\rangle$ is the subalgebra generated by $S$, $N\ge k\ge1$, the excess budget $B$ is a nonnegative integer, and $\log=\log_2$.
The rate lies in $[0,1]$ by Section~\ref{sec:pre}. A class of positive rate is
\emph{critical} if every proper subclass has strictly smaller rate. A \emph{core} of
$\VV$ is a critical subclass of rate $\sigma(\VV)$. A \emph{finite basis} means a finite list
of identities defining exactly the class among finite-dimensional algebras in
the same signature. We will show that for these classes finite basability
is unchanged if the defining list is allowed to use arbitrary polynomial identities,
including repeated variables and mixed degrees.

\begin{theorem}[Finite bases and cores]\label{th:main}
The following assertions hold for generation length.

\begin{enumerate}[label=\textup{(\roman*)}]
\item Over a finite field every finitely based class of rate one contains a finitely
based core. The critical classes of rate one correspond to minimal subshifts on the projective
alphabet of the products. Such a core has a finite basis exactly when its subshift is a periodic orbit.
For least period $p$ a basis of degree at most $\max\{4,2p-2\}$ suffices.
\item Over every field there is a class $\PP$ defined by 24 cubic monomial zeros
in four products, with a unique core $\CC$, such that
\[
 \Lambda_{\PP}(N,k)=\Lambda_{\CC}(N,k)=F_{N-k+2}
 \qquad(N\ge k\ge1),
\]
where $F_1=F_2=1$ and $F_{i+2}=F_{i+1}+F_i$. The core has no finite basis.
Its essential multilinear degrees are exactly $3$ and the odd integers at least $7$.
\item For each integer $q\ge3$ and every field there is a finitely based class of rate
$1/q$ with a unique core having no finite basis. At the same rate there is also a
finitely based critical class.
\end{enumerate}
\end{theorem}

A degree $n$ is \emph{essential} if some multilinear identity of that degree fails on
a finite-dimensional algebra satisfying all lower-degree multilinear identities
of the class. Such an algebra also satisfies all lower-degree polynomial
identities of the class by Lemma~\ref{lem:lift}. In (ii) a witness in each
essential degree $n\ge7$ needs only $(n+5)/2$ dimensions.

Part (i) concerns the existence of \emph{some} finitely based core.
In (ii) the unique core has rate $\log\bigl((1+\sqrt5)/2\bigr)$. No different
choice of minimal subclass inside this parent can restore finite axiomatizability.
Even the complete function of $N$ and $k$ fails to detect the loss. In (iii) we
assert equality of rates, with bounded error in the logarithm of length.

\subsection{Context and proof outline}
Guterman and Kudryavtsev developed characteristic sequences and bounds for lengths of
nonassociative algebras \cite{GK20}. In particular, sharp Fibonacci bounds are known
for quadratic algebras \cite{GK21}. An exact two-product Fibonacci length function
already occurs in \cite{Li1}. The four labels in our example force the order of
multiplication along a long run of exact Fibonacci steps, allowing recovery of
the unique core even from models that only approach the rate.

The excess budget and existence of critical subclasses were studied in \cite{Li1,Li2}.
The chain extraction at the binary maximum and examples of rigidity appear in
\cite{Li4}. We use the extraction to classify all cores at that endpoint over
a finite field and to study their bases. Minimality also occurs
in the theory of codimension growth \cite{GZ}, where one measures dimensions of spaces
of multilinear polynomials modulo identities. Here one measures the number of inputs
needed to span an algebra. Nonfinitely based minimal varieties are known in universal
algebra \cite{Sz}. The minimality considered here is relative to a prescribed positive
rate. Our use of labelled trees and variable permutations is related to the study
of linear groupoid identities \cite{PV}. In particular, the underlying
weighted-depth test in the Fibonacci example is the $(1,2)$ case of Kelly's
classification for medial groupoids \cite{Kelly}. Proposition~\ref{prop:kelly}
makes the correspondence explicit. The question here is how this obstruction
arises in the unique core of a finitely based class with a prescribed length
function.

Sections~\ref{sec:endpoint} and~\ref{sec:periodic} relate exact doublings to symbolic
dynamics and prove (i). In Sections~\ref{sec:fib} and~\ref{sec:obstruction} the two
arguments of a product advance by different amounts along a chain. This creates
equalities between distant leaves that a bounded list cannot enforce. Sections~\ref{sec:coupled}
and~\ref{sec:plain} separate this obstruction from the rationality of the rate.

\section{Grading and finite-dimensional witnesses}\label{sec:pre}

\subsection{Cutting the excess budget}
We recall the argument of \cite{Li1}. A product on elements of $S$ may have
any bracketing, and the elements may repeat. Length counts leaves, so a single
generator used twice has cost two. Let $F_iA$ be the span of words of degree
at most $i$ on $S$, with $F_0A=0$. Each product sends $F_iA\times F_jA$ into $F_{i+j}A$.
The associated graded algebra $G=\bigoplus_{i\ge1}G_i$, with $G_i=F_iA/F_{i-1}A$,
is generated by $G_1=S$ and its last occupied degree is $L(A,S)$. Multilinear
identities pass from $A$ to $G$. On homogeneous lifts all terms project to the same
total degree, and multilinearity handles arbitrary inputs. Identities also pass
to subalgebras and quotients. We will use both operations to obtain subquotients.

Choose an ordered homogeneous basis by selecting a basis of each $G_i$, $i>1$,
from products of earlier basis vectors. These products span by generation in degree
one. For actual excess $b=\dim A-\dim S$, write $d_1\le\cdots\le d_b$ for the degrees above one
and put $d_0=1$. Then $d_i\le2d_{i-1}$ and the length is $d_b$. Hence
$1\le M_{\VV}(B)\le2^B$. Zero products provide admissible examples, and the
integer maxima exist even when the number of generators is free.

For $0\le i\le b$, retain the first $i$ directions above degree one by quotienting
out the rest. The discarded space is an ideal by positivity of degrees, even when
the cut splits a component. This gives $d_i\le M_{\VV}(i)$. In the full algebra
use these $i$ directions together with $G_1$ as generators. A word with $u$ such
inputs has degree at most $u d_i$, so $d_b\le d_i M_{\VV}(b-i)$. Cutting at
$\min\{b,B\}$ when $b\le B+C$ gives
\[
               M_{\VV}(B+C)\le M_{\VV}(B)M_{\VV}(C).
\]
Dividing $B$ into blocks of fixed length $t\ge1$ and a bounded remainder bounds
the upper limit of $\log M_{\VV}(B)/B$ by $\log M_{\VV}(t)/t$. Taking the
infimum over $t$ proves existence of the limit.

\subsection{What a degree cutoff controls}\label{sec:cutoff}

A polynomial is a linear combination of nonempty words. It can have repeated
variables and terms of different degrees. Its degree is the largest degree of
its terms.

\begin{lemma}[Truncation in one variable]\label{lem:lift}
Let $D\ge1$. If a finite-dimensional algebra $A$ satisfies all multilinear
identities of $\VV$ through degree $D$, then $A$ itself satisfies every
polynomial identity of $\VV$ through degree $D$.
\end{lemma}
\begin{proof}
Use the ideal $I=(t)$ in $K[t]/(t^{D+1})$. On $A\otimes_K I$ each
operation uses the corresponding product on $A$ and multiplication on $I$.
This finite-dimensional algebra belongs to $\VV$. Indeed on pure tensors
all terms of a multilinear defining identity have the same second factor.
Through degree $D$ the first factors satisfy the identity by hypothesis,
and in larger degrees the second factor vanishes. Multilinearity suffices
to pass to general inputs.

Write a polynomial identity of $\VV$ of degree at most $D$ as
$f=\sum_{d=1}^D f_d$ by total degree. Evaluating at $a_i\otimes t$ gives
\[
               0=\sum_{d=1}^D f_d(a_1,\ldots,a_l)\otimes t^d .
\]
The vectors $t,\ldots,t^D$ are independent, so each coefficient vanishes
on $A$. This uses neither an infinite field nor division by factorials.
\end{proof}

\begin{corollary}\label{cor:finite}
A multilinear identity class has a finite polynomial basis if and only if
it has a finite multilinear basis. A degree bound for the former works
for the latter.
\end{corollary}
\begin{proof}
Given a polynomial basis of degree at most $D$, take a vector-space basis of
the multilinear identities in each degree from two to $D$ on fixed variable
names. This gives a finite list since the signature is finite. It defines
the class by Lemma~\ref{lem:lift}. Nonzero linear identities are impossible
because all zero-product algebras belong to the class. The converse is immediate.
\end{proof}

\begin{example}[The generating family and the class]\label{ex:finitefield}
The polynomial in Lemma~\ref{lem:lift} must vanish on the \emph{entire} class.
Over $\mathbb F_2$ consider the chains $e_0,\ldots,e_h$ with only
$e_i e_i=e_{i+1}$ for $i<h$. On every chain the polynomial
\[
                 f(x,y)=(xx)(xy)-(xy)(yy)
\]
vanishes. Its coefficient at $e_{i+2}$ is $x_i^3 y_i-x_i y_i^3=0$.
Now extend the height-two chain to $\mathbb F_4$ and regard the result
as an algebra over $\mathbb F_2$. It satisfies every common multilinear
identity of the chains, by expansion on pure tensors. But
$f(\alpha e_0,e_0)=(\alpha^3-\alpha)e_2\ne0$ for
$\alpha\in\mathbb F_4\setminus\mathbb F_2$. Thus ordinary identities of
the generating family alone can impose extra conditions.
\end{example}

\subsection{From replacements to finite algebras}
We will use trees with local restrictions on their internal labels. Call the trees
meeting them admissible. A context is a tree with one hole, possibly the
hole alone. A move replaces a pattern in a context, keeping the trees
substituted for the named variables attached to those same names.
Suppose the multilinear identities of a class are spanned
by inadmissible monomials and by differences of admissible patterns with equal
profiles, where a profile records data about the root and the named leaves.
Assume inadmissibility persists under substitution and in contexts. Assume also that
substituting the same trees into two equal-profile patterns in the same context
gives either two inadmissible trees or two admissible trees of equal profile.

\begin{lemma}[Tree quotient]\label{lem:treequot}
If two admissible trees of degree $n$ have the same profile but cannot be connected
by contextual substitutions of equal-profile differences of lower degrees, their
difference fails on a finite-dimensional model of all lower-degree multilinear
identities of the class.
\end{lemma}
\begin{proof}
Use $n$ leaf names. For every nonempty subset take the equivalence classes
of admissible trees using each name in that subset once, under the stated
moves. Together these classes form a finite basis of a vector space. To
multiply two basis vectors, graft their trees under the product label.
Return zero if the name sets overlap or the graft is inadmissible. Otherwise
return its class. The hypotheses ensure independence of representatives.

Evaluate a lower-degree relation on basis inputs. If any two name sets
overlap, every term vanishes. Otherwise an inadmissible pattern gives zero,
and the two sides of an equal-profile move either both vanish or represent
the same basis vector. Multilinearity gives all required identities. Evaluating
the two degree-$n$ trees at the distinct single-leaf vectors separates their
values, also in characteristic two.
\end{proof}

\section{Cores at the maximal binary rate}\label{sec:endpoint}

Let the products be $\mu_1,\ldots,\mu_s$ and set $\AAp=\mathbb P^{s-1}(K)$.
Choose a representative $\widehat a$ of each letter $a\in\AAp$. A block
$w=a_0\cdots a_{r-1}$ specifies a \emph{diagonal chain} $D(w)$ on
$e_0,\ldots,e_r$ by the table
\[
       \mu_j(e_i,e_i)=\widehat a_{i,j}e_{i+1}\qquad (0\le i<r).
\]
Here $\widehat a_{i,j}$ denotes coordinate $j$ of $\widehat{a_i}$. Unlisted basis
products in this and all later tables are zero. Changing representatives gives
an isomorphic chain by rescaling the basis successively. Consecutive subwords give
subquotients by starting at the corresponding basis vector and truncating.
Degrees $2^i$ show that $e_0$ generates the chain with length $2^r$.

The next lemma gives a quantitative version of the chain argument of
\cite{Li4}. We include it to make the dependence on the field explicit.

\begin{lemma}\label{lem:double}
Over any field, $\sigma(\VV)=1$ exactly when $\VV$ contains diagonal chains of
every height. Then $\Lambda_{\VV}(N,k)=2^{N-k}$ for every $N\ge k\ge1$.
\end{lemma}
\begin{proof}
Use the degrees in Section~\ref{sec:pre}. A run of $r+1$ doublings after $d_j$
gives lines of degrees $2d_j,\ldots,2^r d_j$ and a nonzero component in degree
$2^{r+1}d_j$. Each listed line occurs just once because of the strict inequalities
on either side. The next degree can be produced only by two inputs of the
preceding degree, and products between different listed degrees have no target
after truncation at the final degree. Thus the subalgebra generated by the first
line gives a diagonal chain of height $r$ after quotienting the last component onto
a line on which some final square survives. The top component annihilates the
truncation, so this quotient is allowed.

If every chain of a given height $r\ge1$ is excluded, each full block of $r+2$ consecutive steps contains a
strict step $d_i<2d_{i-1}$ among its last $r+1$ steps. The first step, when present,
gives $d_1=2$. At a strict step the producing pair cannot use two copies of the last
basis vector. Thus $d_i\le d_{i-1}+d_{i-2}\le3d_{i-2}$. Each such block loses a
factor $3/4$ against exact doubling, giving
\[
        M_{\VV}(B)\le 2^B(3/4)^{\lfloor B/(r+2)\rfloor}.
\]
Here the bound increases with the budget. Conversely take a chain of height $N-k$
and adjoin $k-1$ independent zero-product generators by direct sum. All identities
of degree at least two hold on the extra summand. Height zero just means a
one-dimensional zero algebra. This attains the general upper bound.
\end{proof}

\subsection{Recovering a projective language}
Assume for the rest of this section that $K$ is finite. A subshift is a nonempty
closed subset of $\AAp^{\mathbb Z}$ invariant under the shift and its inverse, with
the product topology. Its language $\LL(X)$ consists of all nonempty finite blocks
of its points. A minimal subshift contains no proper subshift. We use the standard
finite-alphabet conventions of \cite{LM}. Define
\begin{align*}
 \CC_X&=\text{the multilinear class generated by all }D(w),\ w\in\LL(X),\\
 X(\VV)&=\{x\in\AAp^{\mathbb Z}:D(w)\in\VV\text{ for every block }w\text{ of }x\}.
\end{align*}
The latter set is closed and shift invariant. It is nonempty precisely at rate
one. Indeed, center words of admissible chains of unbounded height at the origin
and extend arbitrarily on both sides. By compactness there is a convergent
subsequence. Each block in the limit gives a subquotient of one of the chains.
The converse is Lemma~\ref{lem:double}.

\begin{lemma}\label{lem:sep}
For every subshift $X$ we have $X(\CC_X)=X$.
\end{lemma}
\begin{proof}
The inclusion from right to left follows from the definition. A point outside
$X$ contains a block $w=a_0\cdots a_{m-1}$ missing from its language. To detect
this block, for each $a\in\AAp$ multiply one linear form for each $b\ne a$,
vanishing at $\widehat b$ but nonzero at $\widehat a$. Scaling and multiplying by
powers of another form nonzero at $\widehat a$ gives a homogeneous indicator of
$a$ on our representatives in any degree at least $\max(1,|\AAp|-1)$.

Choose $t\ge0$ with $2^t\ge\max(1,|\AAp|-1)$ and extend the occurrence of $w$
by its next $t$ letters. Use a complete binary tree of height $H=m+t$ with
distinct variables. On diagonal-chain basis inputs a nonzero evaluation forces
all inputs to have the same index. At level $j$ from the bottom,
$0\le j<H$, its coefficient uses $2^{H-1-j}$ factors from the corresponding
edge vector. Every multihomogeneous polynomial of these degrees is realized by a
linear combination of labelings, by assigning each monomial's factors to the
vertices at the appropriate levels.

Use the indicators for the first $m$ letters and suitable powers of linear
forms nonzero at the indicated tail letters. This polynomial vanishes on every
chain from $X$, by the absence of $w$. On the extended occurrence it is nonzero
with all inputs $e_0$. Hence the outside point is excluded from $X(\CC_X)$.
\end{proof}

\begin{theorem}\label{th:class}
Over a finite field, the cores of a rate-one class $\VV$ are exactly the classes
$\CC_X$ for minimal subshifts $X\subseteq X(\VV)$, with distinct $X$ giving
distinct classes.
\end{theorem}
\begin{proof}
Each $\CC_X$ has rate one. If $\UU\subseteq\CC_X$ has rate one and $X$ is
minimal, then $\varnothing\ne X(\UU)\subseteq X(\CC_X)=X$, hence equality.
Every generating chain of $\CC_X$ lies in $\UU$, giving $\UU=\CC_X$.
Conversely, for any core $\CC$ choose a minimal subshift $X$ of $X(\CC)$.
Such a subshift exists by compactness and the descending-chain form of Zorn's
lemma. Now $\CC_X\subseteq\CC$ and both have rate one, hence they agree.
Lemma~\ref{lem:sep} gives injectivity.
\end{proof}

\subsection{What a finite list detects}
A defining list of multilinear identities of degree at most $D\ge2$ gives $X(\VV)$
by finitely many forbidden blocks. Indeed a nonzero coefficient of an output
$e_j$ on basis inputs can involve only indices $j-D+1,\ldots,j$, since each edge
lowers the index by one and all input variables occur. Restricting to the corresponding
chain interval preserves this coefficient, using a shorter interval at the initial
end if necessary. It suffices to exclude the failing blocks of lengths at most $D-1$.

Any nonempty subshift given this way contains a periodic point. Take allowed
blocks of length $D-2$ as vertices and blocks of length $D-1$ avoiding all the
forbidden words as directed edges between their prefix and suffix. At $D=2$ use
one empty vertex. A bi-infinite path gives a cycle by repetition, and repeating the
cycle produces the desired point. Thus a finitely based core at rate one has a
periodic orbit as its minimal subshift, by Corollary~\ref{cor:finite}. A finitely
based parent of rate one contains the core of such an orbit. It remains to show
that this core itself admits a finite basis, a statement about all its models.

\section{A linear degree bound for periodic chains}\label{sec:periodic}

Fix a periodic projective sequence of least period $p$ over any field. Write $U=K^s$
and use $\mu_u=\sum_j u_j\mu_j$ for $u\in U$. Let $\ell_i$ be the linear form on
$U$ defined by the representative of the letter in phase $i\in\mathbb Z/p\mathbb Z$.
Write $\CC_{\rm per}$ for the multilinear class generated by all its finite chains.

\begin{theorem}\label{th:per}
The common multilinear identities of these chains follow from those of degrees at
most $D_p=\max\{4,2p-2\}$, in the original signature.
\end{theorem}

\subsection{Depth profiles and permutations}
For this section depth is ordinary edge distance from the root. On basis inputs a
term can give output $e_j$ only if the input at each named leaf $x$ is $e_{j-d_x}$,
where $d_x$ is its depth. With these inputs in range, the coefficient for a root
edge of phase $i$ is
\begin{equation}\label{eq:phase}
            \mathcal E_i(T)=\prod_{v\ {\rm internal}}\ell_{i-d_v}(u_v).
\end{equation}
This follows from the table for $D(w)$, moving down one index per edge. Testing
the coefficient of $e_j$ for all phases in sufficiently long chains shows that an
identity splits over the profiles $(d_x)_x$. Within a profile the sum of the phase
vectors, weighted by the coefficients of the terms, must vanish, and this suffices.

\begin{lemma}\label{lem:perm}
In the periodic class the operations commute in their two inputs and satisfy
\[
 \mu_u(\mu_v(x,y),\mu_w(z,t))=\mu_u(\mu_v(x,z),\mu_w(y,t)).
\]
These identities permit arbitrary permutations of subtrees at one depth while
leaving the shallower vertices and their labels fixed.
\end{lemma}
\begin{proof}
The equations follow from \eqref{eq:phase}. To exchange two subtrees with
different parents, induct on depth. Permute the two parent subtrees into sibling
positions one level higher. Such positions exist because each node other than the
root has a sibling. Use commutativity within the parents and the displayed identity
to exchange the designated children alone. Undo the parent permutation. Siblings
can already be exchanged by commutativity, which also starts the induction.
\end{proof}

The same profile gives the same number of internal vertices at each depth, since
the next level has twice as many vertices as the current level has internal ones.
Working downwards, Lemma~\ref{lem:perm} aligns shapes and the positions of all
named leaves. The remaining issue is to reduce the labels on one fixed shape.

\subsection{Reducing a labelled shape}
\begin{proof}[Proof of Theorem~\ref{th:per}]
In each degree the identity space is the kernel of a finite matrix given by
\eqref{eq:phase} for each profile. We may extend scalars to $E=K(t)$.
Indeed these kernels extend by ordinary row reduction. The subspace spanned
by substitutions of bounded-degree multilinear identities in multilinear contexts
also extends, since it suffices to substitute monomials on disjoint sets of variables
and to take linear combinations. Equality of the two spaces after extension
implies equality over $K$.

Choose $b\in E^s$ with all $\ell_i(b)\ne0$, for instance
$(1,t,\ldots,t^{s-1})$. Normalize each form to have $\ell_i(b)=1$.
The normalization multiplies each phase row for a fixed profile by a nonzero
scalar, since the numbers of internal vertices at each depth are fixed. All
kernels are unchanged. In $E^p$ products will be coordinatewise and $VW$ for
two subspaces denotes the span of their products. Put
\[
  L=\{(\ell_i(u))_i:u\in E^s\},\quad
  (\tau z)_i=z_{i-1},\quad
  A_0=E\mathbf 1,\qquad A_r=L\,\tau L\cdots\tau^{r-1}L\quad(r\ge1).
\]
The vector $\mathbf 1$ belongs to $L$, so these spaces increase.
Since $A_{j+1}=L\,\tau A_j$, equality persists once attained. Let $r$ be the
first index with $A_r=A_{r+1}$. Counting dimensions gives $0\le r\le p-1$.

\paragraph{Reducing long paths.}
On a path of $r+1$ consecutive internal vertices, replace every side subtree
and both children of the last vertex by distinct variables. The vectors in \eqref{eq:phase} for this pattern span $A_{r+1}$, which is already spanned by the labelings with last label $b$, since
$A_r=A_{r+1}$. Resetting the last label to $b$ thus uses a linear combination
of changes at earlier vertices and an identity of degree $r+2\le p+1\le D_p$.
Apply this operation in order of decreasing depth. All labels at depth at
least $r$ become $b$, and a later change never affects a deeper label.
If $r=0$ all terms now agree, and a vanishing phase sum means that their
coefficients sum to zero.

\paragraph{Selecting the remaining labels.}
Suppose $r>0$. For a tree of maximum leaf depth $H$ put $h=\min(H,r)$. Using
Lemma~\ref{lem:perm} from the root down, arrange the shape so that the
internal vertices at each depth precede all leaves there, from left to right.
All terms can be put on this same shape with the same named leaf positions.
Within one depth even two internal \emph{labels} can be exchanged without
changing any other label or leaf. Exchange their subtrees and then exchange
back the corresponding left children and the corresponding right children
as entire subtrees at the next depth.

Start a set $R$ with the first internal vertex at each depth $0,\ldots,h-1$.
These form the leftmost path. Products of their phase factors span $A_h$, of dimension
at least $h+1$ by the choice of $r$. Process the remaining vertices of these
depths in order of depth and then from left to right. At depth $d$ multiply
the current subspace by $\tau^d L$ and retain the vertex in $R$ only if the
dimension increases. Since $\mathbf1\in \tau^d L$, a step without increase
does not change the subspace, and repeating it at the same depth does
nothing. Thus $R$ is an initial segment at each depth, and
\[
             |R|\le h+p-\dim A_h\le p-1.
\]
Products of factors at the vertices of $R$ span the whole remaining image.

\paragraph{Counting the required ancestors.}
We need $R$ alone or $R$ together with the next internal position at a
single depth. Let $m_d\ge1$ be the resulting number of selected positions
at depth $d$, with $m=\sum_{d=0}^{h-1}m_d\le p$. Retain these positions
and their ancestors. Because the children at any depth occur in consecutive
pairs and the chosen positions come first, the retained internal counts obey
\[
       k_h=0,\qquad k_d=\max\{m_d,\lceil k_{d+1}/2\rceil\}
             \quad(0\le d<h).
\]
For $d<h-1$ we have $k_d-1\le m_d-1+(k_{d+1}-1)/2$, and
$k_{h-1}=m_{h-1}$. Summing yields
\[
                    \sum_{d=0}^{h-1} k_d\le 2m-h .
\]
For $h\ge3$ the pattern has at most $2p-3$ internal vertices and hence
degree at most $2p-2$. For $h\le2$ it has at most three internal vertices
and degree at most four.

\paragraph{Applying the count.}
To reset a label outside $R$ at depth less than $h$, move it to the first
position after $R$ at that depth by the label exchange above. Call that
position $z$. On $R\cup\{z\}$ the product of the assigned phase factors is
a linear combination of products on $R$ with label $b$ at $z$. Retain
the counted ancestors, leaving their other labels fixed on both sides.
Their common factors preserve the equality in each phase. Cutting the
remaining attached subtrees to distinct variables now gives an identity
of degree at most $D_p$. Substitute back and undo the label exchange.
Only labels in $R$ and the one being reset have changed. Repeating makes
all labels outside $R$ equal to $b$.

Finally retain only $R$ and its ancestors. All cut subtrees have the
same labels in every term and contribute one to every phase. The remaining
vanishing phase sum is an identity on the counted pattern, again of degree
at most $D_p$. Substitution recovers the relation on the full tree.
\end{proof}

There are only finitely many multilinear words on a fixed set of variables, so
the theorem yields a finite basis. Together with Section~\ref{sec:endpoint} it
proves Theorem~\ref{th:main}\textup{(i)}. The use of a finite field in that
assertion concerns the alphabet and the finite directed graph. The degree bound
for an individual periodic sequence is independent of the field.

\section{A unique core with the Fibonacci length function}\label{sec:fib}

Return to an arbitrary field $K$. Use four products $\mu_i$ with indices in
$\mathbb Z/4\mathbb Z$. Let $\PP$ be given by the following 24 cubic identities,
with no symmetry assumption on the products.
\begin{equation}\label{eq:parent}
 \mu_i(\mu_j(x,y),z)=0\quad(j\ne i-1),\qquad
 \mu_i(x,\mu_j(y,z))=0\quad(j\ne i-2).
\end{equation}
A standard chain of height $h\ge1$ and initial index $a$ has basis
$e_a,\ldots,e_{a+h+1}$ and table
\begin{equation}\label{eq:fib}
         \mu_{j\bmod4}(e_{j-1},e_{j-2})=e_j\qquad(a+2\le j\le a+h+1).
\end{equation}
There are four initial phases. Only a product labelled $j$ can produce $e_j$,
so every chain satisfies \eqref{eq:parent}. Let $\CC\subseteq\PP$ be the multilinear
class generated by these chains.

\begin{theorem}\label{th:fib}
Over every field,
\[
           \Lambda_{\PP}(N,k)=\Lambda_{\CC}(N,k)=F_{N-k+2}.
\]
For $\UU\subseteq\PP$ the equality $\sigma(\UU)=\log\ph$, where
$\ph=(1+\sqrt5)/2$, is equivalent to $\CC\subseteq\UU$. If $\UU$ excludes
one standard chain of height $h$ then
\begin{equation}\label{eq:fibgap}
        \sigma(\UU)\le\log\ph+\frac{\log(1-\ph^{-5})}{h+8}.
\end{equation}
Thus $\CC$ is the unique core of $\PP$.
\end{theorem}

\subsection{The sharp upper bound and its attainment}
Following the two-product estimate of \cite{Li1}, for a generated model of $\PP$
take the basis from Section~\ref{sec:pre},
now including the $k$ generators in the ordered degree list $w_1,\ldots,w_n$.
Record the producing label of each basis vector of degree greater than one.
No such vector can occur in both slots of a nonzero product. Its label would
have to be both $i-1$ and $i-2$. If $n>k$, we have $w_{k+1}=2$ and
\begin{equation}\label{eq:rec}
                   w_i\le w_{i-1}+w_{i-2}\qquad (i\ge k+2).
\end{equation}
Indeed distinct indices give at most this sum, and repeating a generator gives
two. Induction gives $w_n\le F_{n-k+2}$, also when $n=k$.

Let $B=N-k\ge1$. In a height-$B$ chain, put both initial vectors in degree one
and $e_{a+j}$ in degree $F_{j+1}$ for $j\ge2$. These degrees are additive.
The subalgebra generated by $s=e_a+e_{a+1}$ is precisely
\[
                \langle s,e_{a+2},\ldots,e_{a+B+1}\rangle_K .
\]
The first new vector is $\mu_{a+2}(s,s)$, the next is $\mu_{a+3}(e_{a+2},s)$
when present, and thereafter \eqref{eq:fib} applies directly. Homogeneity
forces the assigned costs. Adding $k-1$ zero-product generators attains the
bound. For $B=0$ take all products zero. Thus both rates equal $\log\ph$,
which is irrational. Indeed $\ph^b=2^a$ for positive integers $a,b$ would
give $(-1)^b=2^{2a}$ upon taking the norm from $\mathbb Q(\sqrt5)$.

\subsection{When an exact run forces a chain}
Call a step of \eqref{eq:rec} exact if equality holds, and strict otherwise.

\begin{lemma}\label{lem:run}
A run of $h+5$ exact steps yields all four phases of the height-$h$ chain
as subquotients of the associated graded algebra.
\end{lemma}
\begin{proof}
Write the run as $j+1,\ldots,j+R$, with $R=h+5$ and $j\ge k+1$.
Its degrees strictly increase. The degrees $w_{j+1},\ldots,w_{j+R-1}$
therefore occur once in the full list. For $j+3\le i\le j+R$, only the
indices $i-1,i-2$ in one order or the other can produce $w_i$. Every other
distinct pair has smaller sum, and repeated inputs give at most two.
At the final index the same argument applies to every product spanning the
component. The factors have strictly smaller degrees, so a possible tie at
the output cannot supply any additional inputs.

Write $a_l$ for the producing labels. With inputs $i-1,i-2$ in that order
one must have
\[
       (a_{i-1},a_{i-2})=(a_i-1,a_i-2).
\]
With the reverse order the right side is interchanged. The latter makes
$a_i$ and $a_{i-1}$ differ by two modulo four, precluding the next exact
step. Hence the forward order is forced through $j+R-1$, and it is forced
also at the last step by the already fixed preceding two labels. For each
of these outputs the label and order are unique. In particular the last
component, spanned by the one possible product, is a line.

In other words, a forward step requires
$a_{i-1}-a_{i-2}=1$, a reversed step requires $-1$, and a reversed step
leaves difference $2$, allowing neither continuation. The labels in the
run from $j+1$ onwards therefore advance by one. Start at any of
$j+1,\ldots,j+4$, retain two consecutive lines as generators and truncate
above the last of the desired $h+2$ lines. There are no intervening
degrees. A square of the first line is zero, and at every later output
the only possible product and its order have just been determined.
Normalize its nonzero value recursively by rescaling the new basis vector.
The resulting table is \eqref{eq:fib}. The four choices of start give
every phase.
\end{proof}

\begin{proof}[Proof of the rate assertion in Theorem~\ref{th:fib}]
Set $P_i=w_i+\ph^{-1}w_{i-1}$ for $i\ge k+1$. Then $P_i\le\ph P_{i-1}$
for each step. If $i=t+4$ is strict, $t\ge k+1$, the two largest indices
cannot be the producing pair, so $w_i\le w_{i-1}+w_{i-3}$. Start a reference
Fibonacci recurrence $v$ at $v_{t-1}=w_{t-1}$ and $v_t=w_t$. We have
$w_l\le v_l$ through $i$ and
\[
     w_i\le v_{i-1}+v_{i-3}=v_i-v_t,\qquad
     P_{t+4}\le\ph^4P_t-w_t\le(1-\ph^{-5})\ph^4 P_t .
\]
Here $P_t\le\ph w_t$. Excluding a height-$h$ chain forces a strict step
among the last $h+5$ steps of every full block of $h+8$ by Lemma~\ref{lem:run}.
The four-step loss lies inside the block, so these losses may be multiplied
over disjoint blocks. Since $P_{k+1}=\ph^2$, at actual
excess $b\ge1$ this gives
\[
       L(A,S)\le\ph^{b+1}(1-\ph^{-5})^{\lfloor(b-1)/(h+8)\rfloor}.
\]
The bound increases with $b$ because $\ph(1-\ph^{-5})>1$. This proves
\eqref{eq:fibgap}. Every subclass retaining the rate therefore contains all
standard chains, hence $\CC$. Containment suffices by the exact length formula.
In particular a proper subclass of $\CC$ has smaller rate.
\end{proof}

\section{The essential degrees of the Fibonacci core}\label{sec:obstruction}

\subsection{Weighted profiles}
Give a left edge weight one and a right edge weight two. The depth of a vertex is
the sum of weights on its path from the root. A tree with root label $i$ is
admissible if the label at each internal vertex of depth $d$ is $i-d$ modulo
four. Every inadmissible term vanishes by \eqref{eq:parent}. The profile of an
admissible multilinear term records $i$ and the depth $d_x$ of each named leaf.

\begin{lemma}\label{lem:fibprofile}
A multilinear polynomial is an identity of $\CC$ exactly when in each admissible
profile the coefficients sum to zero. A failure in degree $D\ge2$ is detected
on a standard chain of height $2D-3$.
\end{lemma}
\begin{proof}
For a target output $e_j$, the chain table forces $i\equiv j\bmod4$ and input
$e_{j-d_x}$ at $x$. Conversely, whenever the target and these inputs are present,
all internal indices are present. In particular each internal index is at least
two above the initial index, as seen from its right child. The coefficient of
$e_j$ is therefore exactly the indicated sum. All depths are at most $2D-2$.
Choose $j$ with the desired residue and take the interval from $j-2D+2$ to $j$.
This realizes the test for any one profile.
\end{proof}

Thus imposing any degree-$D$ multilinear identity that fails in $\CC$ reduces
the parent rate by at least $-\log(1-\ph^{-5})/(2D+5)$, by \eqref{eq:fibgap}.
Equal-profile replacements preserve admissibility in both directions, since
the root label is fixed and each substituted tree attaches with a prescribed
residue determined by the depth of its variable. Depths add under substitution,
so the full profile is preserved.

\subsection{The link with medial groupoids}
There is a direct precedent for the obstruction in these profiles. Kelly
\cite{Kelly} determined finite basability for operations
$\delta^a x+\delta^b y$ on the integral group ring of an infinite cyclic
group with generator $\delta$, for coprime $a,b$. His classification gives
nonfinite basability at $(1,2)$ without a constant symbol. Here is the precise
connection, including the restriction to finite-dimensional models.

\begin{proposition}\label{prop:kelly}
Fix $D\ge3$. The multilinear identities of $\CC$ through degree $D$ define $\CC$
if and only if the groupoid identities for $x*y=\delta x+\delta^2 y$
follow by equational deduction from those with at most $D$ leaves per side.
\end{proposition}
\begin{proof}
In a groupoid term the coefficient of a variable $x$ is the sum of
$\delta^d$ over its occurrences of weighted depth $d$. These coefficients
are tested separately by setting $x=1$ and the other inputs to zero in the
group ring. Distinct powers are independent over $\mathbb Z$. Thus every
valid identity pairs occurrences by variable and depth. Giving the matched
occurrences distinct names yields a valid linear identity of the same size,
from which the original follows by identification of variables.

We may therefore use linear identities as rules. On a term with distinct
names their contextual instances preserve the names and depths. Every such
move lifts to an admissible move for any prescribed root residue, since the
internal labels are forced. Conversely every admissible equal-profile move
forgets to such a rule. The cubic zero relations dispose of all inadmissible
terms. If the rules connect each profile, Lemma~\ref{lem:fibprofile} proves
sufficiency on the algebra side. If a connection fails, the construction
of Lemma~\ref{lem:treequot} on the names of the two disconnected terms,
using only moves through $D$, separates them in finite dimension. This
proves the equivalence.
\end{proof}

In particular the unlabelled finite basis obstruction is already present
in Kelly's problem. We give the direct argument below to track the degrees
and dimensions of witnesses in the four-product class. The argument is independent of that classification. The group-ring operation
is additive on pairs, whereas the chain products are bilinear.

\begin{theorem}\label{th:essential}
The essential degrees of $\CC$ are exactly $3$ and $2m+3$ for $m\ge2$.
For each $n=2m+3$ with $m\ge2$, there is an algebra of dimension
$m+4=(n+5)/2$ satisfying all polynomial identities of $\CC$ of degree
less than $n$ but failing a multilinear identity of degree $n$.
\end{theorem}

\subsection{A pair of leaves that cannot be separated}
We prove Theorem~\ref{th:essential} in three steps. Let $m\ge2$. Use root label zero and all other labels as prescribed by
admissibility. Write $L,R$ for left and right child positions. Make $L$
internal and $LR$ a leaf. At $LL$ and $R$, both of depth two, place two
right combs of $m$ internal vertices each. At every vertex of a comb the left
child is a leaf and the right child continues the comb or ends in a leaf.
Figure~\ref{fig:seven} shows the case $m=2$.
All $n=2m+3$ leaves have distinct names. The two terminal sibling pairs are
$(x,y)$ and $(x',y')$, at depths $2m+1,2m+2$ within each pair. Exchange
$x$ and $x'$ alone to obtain $T'$ from $T$. Lemma~\ref{lem:fibprofile}
gives the identity $T-T'$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.92cm,y=-0.52cm,thick,draw=ink,
 dot/.style={circle,fill=ink,inner sep=1.8pt},every node/.style={font=\small}]
\foreach \j in {0,...,6}{
 \draw[thin,black!14] (-5,\j)--(4.6,\j);
 \node[anchor=east,text=black!60] at (-5.1,\j){\j};}
\node[anchor=south east,text=black!70] at (-5,-0.25){depth};
\draw (0,0)--(-2,1)--(-3.3,2)--(-4.4,3);
\draw (-2,1)--(-1,3) (-3.3,2)--(-2.65,4)--(-3.55,5)
      (-2.65,4)--(-1.75,6);
\draw (0,0)--(2,2)--(1,3) (2,2)--(3,4)--(2.1,5) (3,4)--(3.9,6);
\foreach \u/\v in {0/0,-2/1,-3.3/2,-2.65/4,2/2,3/4}
 \node[dot] at (\u,\v){};
\foreach \u/\v/\s in {-4.4/3/a,-1/3/b,1/3/c,-3.55/5/x,-1.75/6/y,2.1/5/x',3.9/6/y'}
 \node[fill=white,inner sep=1.2pt] at (\u,\v){$\s$};
\draw[ink,dashed,<->](-3.2,5)--(1.75,5);
\end{tikzpicture}
\caption{The first obstruction above degree three. The dashed arrow exchanges
the two depth-five leaves and changes their partners at depth six. Each dot
at depth $d$ carries label $-d\bmod4$.}\label{fig:seven}
\end{figure}

Let $I_d,l_d$ count internal vertices and leaves of depth $d$, taking negative
indices as zero. For every such tree,
\[
       I_d=\mathbf1_{\{d=0\}}+I_{d-1}+I_{d-2}-l_d .
\]
Here $I_0=I_1=1$ and $I_{2j}=2$ for $1\le j\le m$, with all other
$I_d=0$. At every occupied depth the vertices are either all internal or all
leaves. Consequently the leaf counts force the ordered shape. In particular
the four deepest leaves must form exactly two terminal pairs.

A lower-degree replacement cannot include both terminal parents as internal
vertices of its pattern. Their paths to the root together contain every
internal vertex. Thus at least one terminal pair remains intact, either
outside the change or inside a substituted subtree. Even a move strictly
below a terminal parent cannot affect its children, which are leaves.
Preserving one pair forces the other, since there are just two leaves at
each of the last two depths. No sequence of these moves reaches $T'$.
Lemma~\ref{lem:treequot} proves essentiality.

\subsection{A small algebra that separates the two trees}

The two terminal parents only have to test whether their inputs agree
on two distinguished basis elements. Both tests can use the same chain
of outputs. Take the basis
\[
          u,v,\quad W_1,\ldots,W_m,\quad P,O .
\]
For $\lambda_k=-2(m-k+1)\bmod 4$, the nonzero products are
\begin{equation}\label{eq:fibsmall}
\begin{aligned}
 \mu_{\lambda_1}(u,u)&=\mu_{\lambda_1}(v,v)=W_1,\\
 \mu_{\lambda_k}(v,W_{k-1})&=W_k \qquad (2\le k\le m),\\
 \mu_3(W_m,v)&=P,\qquad \mu_0(P,W_m)=O .
\end{aligned}
\end{equation}
Give $x,y$ the input $u$ and every other leaf the input $v$. The value of
$T$ is $O$. After the swap both terminal products vanish, so $T'$ gives zero.

We verify all lower-degree relations. Inadmissible monomials vanish by
the table. Expand any basis element into a word on $u,v$ using the
table backwards. The only choice is at $W_1$. Thus $O$ has exactly four
expansions, all of shape $T$. Each terminal pair is independently $(u,u)$
or $(v,v)$, and all remaining leaves are $v$. At every internal position
the value is the same in the four expansions. Every expansion of every
other basis element occurs as a subtree of one of them.

Take a nonzero evaluation on basis inputs of a pattern of degree between
two and $n-1$. Expand the inputs and complete the resulting tree in a
context to an expansion of $O$, with empty context if the output is $O$.
Give all individual occurrences of $u,v$ distinct temporary names. Replacing
the pattern by any other of the same profile preserves the full shape and
the two terminal pairs, as proved above. On restoring $u,v$ this gives
one of the four expansions of $O$. The root of the replaced pattern is at
the same internal position, so its value is unchanged. Applying the argument
in either direction covers all basis evaluations, including those with zero
on one side.

Lemma~\ref{lem:fibprofile} now gives all lower-degree multilinear
identities. Lemma~\ref{lem:lift} gives the polynomial identities at the
same cutoff on this very algebra. Its dimension is $m+4=(n+5)/2$.
In particular six dimensions suffice in Figure~\ref{fig:seven}.

\subsection{Why the list of degrees is exhaustive}
There are no degree-two identities by the profile test. Degree three is
essential by \eqref{eq:parent}, for example by taking a one-dimensional
algebra with $\mu_0(e,e)=e$. In every larger degree all inadmissible
terms vanish by a cubic identity. It remains to connect terms of the same
admissible profile when $n=5$ or $n$ is even.

First align their shapes in order of increasing depth. The counts $I_d$
are determined. If an internal subtree and a leaf at the same depth must
trade positions, use the pattern consisting of their paths from their
lowest common ancestor, with only the strict ancestors on the paths kept
internal. Place distinct variables at the frontier. Exchanging the two
designated variables gives an equal-profile identity of smaller degree,
since the internal subtree itself was cut off. This aligns the status of
the two positions without affecting earlier depths. Repeat until the
shapes, and hence their internal labels, agree.

It suffices now to transpose two named leaves at a common depth $d$.
The same path argument works unless their lowest common ancestor is the
root and their strict ancestors exhaust the internal vertices. In that
case each root branch contains just one path to a designated leaf, with
only leaves off the paths. Depth two gives only degree three, so assume
$d>2$.

For each $2\le r<d$ each branch contains a vertex at depth $r$. If the
path skips $r$ by a right step, the left sibling has depth $r$. If both
an internal vertex and a leaf occur at $r$, one can therefore select such
a pair in opposite branches. Exchange the internal subtree with that leaf
as above. Both designated leaves now lie in the same proper root branch.
Transpose them there by a lower-degree identity and undo the first
exchange. This works even if the internal subtree has acquired a different
leaf name, since it is substituted for a variable.

Otherwise every depth below $d$ is uniform in status. We have $I_0=I_1=1$
and $I_2=2$, since the right path continues. For $3\le r<d$ each positive
$I_r$ equals $I_{r-1}+I_{r-2}$ and cannot exceed two. The sum at $r=3$
is three, so if $3<d$ then $I_3=0$. Thereafter every positive count is two
by induction. No internal vertex occurs at or beyond $d$. The total number
of internal vertices is even, and $n$ must be odd.

For $n=5$ only the root, $L$, $LL$ and $R$ are internal. The left children
of $LL,R$ at depth three can each be exchanged with the extra leaf $LR$
by a lower-degree move, since each such move omits the other terminal
parent. These transpositions generate all permutations at depth three.
For the two right children at depth four, exchange the whole subtrees at
$LL,R$ by a cubic identity, then restore their left children by the preceding
moves. This completes the proof of Theorem~\ref{th:essential}.

\begin{corollary}
Let $\PP_D$ be the class defined by the multilinear identities of $\CC$ of
degrees through $D\ge3$. Each has a finite basis and the exact length function
of $\CC$. We have $\bigcap_{D\ge3}\PP_D=\CC$, and
$\PP_n\subsetneq\PP_{n-1}$ holds for $n\ge4$ exactly at odd $n\ge7$.
\end{corollary}
\begin{proof}
Take bases of the finitely many identity spaces. The inclusions
$\CC\subseteq\PP_D\subseteq\PP$ give the length formula. The rest follows
from the definition of essentiality and Theorem~\ref{th:essential}.
\end{proof}

In particular no finite list defines $\CC$, even with arbitrary polynomial
identities by Corollary~\ref{cor:finite}. This proves
Theorem~\ref{th:main}\textup{(ii)}.

\section{Failure of finite basis inheritance at reciprocal rates}\label{sec:coupled}

The next construction separates two roles of the multiplication table. At the main
levels a product doubles the degree. Between them, a second kind of product forces
an extra dimension at almost every doubling. The resulting rate is rational. The
extra levels also allow two long branches whose terminal inputs cannot be separated
by identities of lower degree.

\subsection{The windows and a finite parent}

Fix $a\ge2$ and put $q=a+1$. Use the $a^3+2a^2$ binary operations
$A_{o,u,v}$, $B_{u,v}$ and $C_{o,v}$, with each subscript ranging from $1$ to $a$.
For integers $l<n$, the window $W(l,n)$ has basis
\[
 U_i^u\quad(l\le i\le n,\ 1\le u\le a),\qquad V_i\quad(l\le i\le n-2).
\]
The nonzero products, when all indicated vectors are present, are
\begin{equation}\label{eq:coupled-window}
 \begin{aligned}
 A_{o,u,v}(U_i^u,U_i^v)&=U_{i+1}^o,\\
 B_{u,v}(U_{i+1}^u,U_i^v)&=V_i,\\
 C_{o,v}(V_i,U_i^v)&=U_{i+2}^o .
 \end{aligned}
\end{equation}
The degrees of $U_i^u,V_i$ are respectively $2^{i-l},3\cdot2^{i-l}$.
Translation of the indices preserves the table. Write $\mathcal C_a$ for the class
defined by all common multilinear identities of these windows.

Assign the input and output labels
\[
 A_{o,u,v}\colon(U^u,U^v)\to U^o,\qquad
 B_{u,v}\colon(U^u,U^v)\to V,\qquad C_{o,v}\colon(V,U^v)\to U^o.
\]
The labels specify a finite list of identities defining the parent $\mathcal P_a$.
The variables range over the entire algebra, with no prescribed decomposition.
\begin{enumerate}
\item In a composition of two products, a mismatch of the inner output and the
outer slot gives zero. This includes mismatched coordinates.
\item On a matching internal edge of type $U$, changing the output coordinate
and the required slot coordinate to any common new coordinate preserves the value.
\item Impose $A_{o,u,v}(x,y)=A_{o,v,u}(y,x)$ and
\begin{equation}\label{eq:coupled-gate}
 C_{o,t}(B_{u,v}(x,y),z)=A_{o,u,1}(x,A_{1,v,t}(y,z)).
\end{equation}
\end{enumerate}
These quadratic and cubic identities hold in the windows. In particular, both sides
of \eqref{eq:coupled-gate} are nonzero on precisely the basis triples
$(U_{i+1}^u,U_i^v,U_i^t)$ with $i+2\le n$, and both give $U_{i+2}^o$.
Thus $\mathcal C_a\subseteq\mathcal P_a$.

\begin{theorem}\label{th:coupled}
Over every field and for all $B,k\ge1$,
\begin{equation}\label{eq:coupled-sandwich}
 \left\lceil B/q\right\rceil
 \le \log\Lambda_{\mathcal C_a}(k+B,k)
 \le \log\Lambda_{\mathcal P_a}(k+B,k)\le B/q+2 .
\end{equation}
A multilinear subclass of $\mathcal P_a$ has rate $1/q$ exactly when it
contains $\mathcal C_a$. If it excludes $W(0,H)$, its rate is at most
$1/q-\eta_a/(H+5)$ for a field-independent $\eta_a>0$ and $H\ge1$.

The unique critical core $\mathcal C_a$ has no finite polynomial identity basis.
For every even $n=2m+2\ge4$ an algebra of dimension $am+6$ satisfies
all polynomial identities of the core of degree less than $n$ but fails
one of its multilinear identities of degree $n$. Thus each such $n$ is essential.
\end{theorem}

\subsection{Counting dimensions between successive levels}

We prove Theorem~\ref{th:coupled} in three steps. For the lower bound in
\eqref{eq:coupled-sandwich}, take $W(0,h)$, $h\ge1$. Starting with $U_0^1$,
the $A$-products generate all main vectors above level zero. The $B$-products
then give every auxiliary vector, using coordinate one at the bottom level.
These vectors and $U_0^1$ span a subalgebra by \eqref{eq:coupled-window}. Quotient the terminal main
component onto one coordinate. The deleted subspace is an ideal by the grading.
The excess is $a(h-1)+(h-1)+1=q(h-1)+1$, and the length is $2^h$ by homogeneity.
Take $h=\lceil B/q\rceil$ and add $k-1$ independent zero-product generators
to obtain the lower bound.

For the upper bound take the associated grading $G$ of a generated model of
$\mathcal P_a$ with length $L$ and actual excess $b\le B$. Suppose $L>2$.
In a nonzero top word, every nonroot $B$-product is the left child of a
$C$-product by the mismatch rule. Eliminate each such pair by
\eqref{eq:coupled-gate}. If a $B$ remains at the root, keep its larger child,
and otherwise keep the entire word. We now have a nonzero word of degree
$L_*\ge L/2$ built from $A,C$, with a leaf on the left of each $C$.

Follow larger children to a leaf, choosing the right child in a tie at $C$.
Read the path upwards with degrees
\[
 1=b_0<b_1<\cdots<b_h=L_*,\qquad r_j=b_j/b_{j-1}\le2.
\]
At every internal path level $1\le j<h$, varying the output coordinate of the
subtree at $b_j$ gives $a$ independent values $v_{j,u}$. Indeed the parent with
its corresponding slot changed to $u$, and its other input fixed, gives the
original nonzero parent value on $v_{j,u}$ and zero on the other vectors.
This costs $a(h-1)$ dimensions, plus one at $b_h$.

Let $J$ consist of the $j\ge2$ for which $r_j>3/2$ and the operations at
$j-1,j$ are both $A$. By symmetry and the coordinate change rule, the two
products can be written as the right side of \eqref{eq:coupled-gate} with
$\deg x=b_j-b_{j-1}$, $\deg y=b_{j-2}$ and $\deg z=b_{j-1}-b_{j-2}$.
The left side then supplies a nonzero $B$-value, detected by applying $C$
with the other input fixed at $z$. Its degree satisfies
\[
 s_j=b_j-b_{j-1}+b_{j-2},\qquad b_{j-1}<s_j<b_j .
\]
Indeed $\deg x>b_{j-1}/2$ and $\deg y\ge b_{j-1}/2$. These gaps are disjoint.
The remaining dimension budget is
\[
 E=b-a(h-1)-|J|-1\ge0 .
\]

For $j\ge2$ let $p$ count the ratios below $5/3$ and $d$ those at most $3/2$.
Let $t$ count the $C$-steps with $b_{j-1}\ge4$. At a $C$-step we have
$r_j=1+1/b_{j-1}$, so the $t$ steps have ratio at most $5/4$ and are included
in $d$. A step with $j\ge2$ and $r_j>3/2$ missed by $J$ must follow a $C$.
At most one such preceding $C$ is uncounted by $t$, since the step with
$r_j>3/2$ ends at $b_j\ge4$ and all subsequent $C$-steps then count.
Consequently
\[
 |J|\ge h-2-d-t,\qquad b\ge qh-q-d-t+E .
\]
Put
\[
 \kappa=\min\{\log(4/3)-1/q,\ \log(8/5)-2/q,\ \log(6/5),\ 1/q\}>0 .
\]
Positivity follows from $q\ge3$, $(4/3)^3>2$ and $(8/5)^3>4$. Summing
$\log(2/r_j)$ gives
\[
 h-\log L_*\ge(d-t)\log(4/3)+t\log(8/5)+(p-d)\log(6/5)
 \ge(d+t)/q+\kappa p.
\]
Combining these estimates yields
\begin{equation}\label{eq:coupled-deficit}
 \log L\le b/q+2-\kappa(p+E).
\end{equation}
This proves \eqref{eq:coupled-sandwich}, since $L\le2$ is immediate.

\subsection{Recovering a window}

A step at $j\ge3$ with $r_j<2$ and both $r_{j-1},r_j\ge5/3$ forces an
additional dimension. The sibling degree satisfies
\[
 b_{j-2}\le (3/5)b_{j-1}<(2/3)b_{j-1}\le b_j-b_{j-1}<b_{j-1}.
\]
Even if the sibling lies in the charged degree $s_{j-1}$, the current $A$
kills the charged $B$-value and is nonzero on the sibling, so the sibling
is independent of that value. The gaps are distinct. Thus at most $2+2p+E$
steps fail to double exactly.

Call a transition $j$ clean when $3\le j\le h-1$, $j\in J$, steps $j-1,j$
both double, both endpoint components have dimension $a$, and the intervening
gap contains only the charged line in degree $s_j$. At most $12(1+p+E)$
transitions fail these conditions. Indeed the boundary costs at most three,
nonmembership in $J$ costs at most $2+2p$, and the two doubling requirements
cost at most $2(2+2p+E)$. Surplus dimensions at the endpoints affect at most
$2E$ transitions, and surplus dimensions in the gaps at most $E$.

Consider a run of clean transitions. The main degrees double. Between
$b_{j-1}$ and $b_j$ the only occupied degree is $s_j=3b_{j-1}/2$, since
$b_{j-2}=b_{j-1}/2$. At each retained main index $j$ the vectors $v_{j,u}$ form a basis. The parent tests used above kill every $B$-value, so
all $B$-values in that main component vanish. In each intermediate line the
detecting $C$ kills every $A$- or $C$-value, so all such values there vanish.

For a clean transition from $b_j$ to $b_{j+1}$ expand the sibling in the basis
at $b_j$. Only the coefficient $\lambda_j$ at the requested coordinate can
contribute, and it is nonzero. Changing the two internal coordinates separately
and varying the output coordinate gives
\[
 v_{j+1,o}=\lambda_j A_{o,u,v}(v_{j,u},v_{j,v})\qquad(1\le o,u,v\le a).
\]
Rescale each basis by a common nonzero scalar, using
$c_{j+1}=c_j^2/\lambda_j$ from one level to the next. On writing $U_i^u$
for the rescaled bases at successive levels, the $A$ entries now have
coefficient one.

For three consecutive levels, \eqref{eq:coupled-gate} gives
\[
 C_{o,t}(B_{u,v}(U_{i+1}^u,U_i^v),U_i^t)=U_{i+2}^o .
\]
All the indicated $B$-values lie in a single line. Fixing $o,t$ gives an
injective test on that line, so the values coincide. Denote their common
value by $V_i$. This recovers the required $C$ entries. For the reversed pair
the same test gives
\[
 C_{o,t}(B_{u,v}(U_i^u,U_{i+1}^v),U_i^t)
 =A_{o,u,1}(U_i^u,A_{1,v,t}(U_{i+1}^v,U_i^t))=0 .
\]
Indeed the inner $A$ on the right would lie in the intermediate line of
degree $3\cdot2^i$ in the rescaled units, where all $A$-values vanish.
Injectivity on that line now forces the reversed $B$-value to be zero.

All mismatched coordinates or types vanish because the chosen vectors are
multiples of product values with the specified output labels. After dividing
degrees by the first retained main degree, two main degrees can sum to a
main degree only if equal, and to an auxiliary degree only if adjacent.
The sum $3\cdot2^i+2^j$ is a power of two only when $j=i$, by the binary
expansion. These facts and the vanishing just proved exhaust all products
within the retained range.

A clean run of length $H+4$ therefore suffices to extract $W(0,H)$. Choose
$H+1$ consecutive interior main components, truncate above the last one,
and retain their span together with $V_0,\ldots,V_{H-2}$, indexing the first
chosen main level by zero. The omitted first gap has degree $3/2$ in the
rescaled units and cannot be produced by two retained inputs. The verified
table gives a subalgebra of the truncation, hence the desired subquotient.

If a multilinear subclass excludes $W(0,H)$, such a run is impossible.
With $R=H+4$ the bound on failed transitions implies
$h\le R(1+12(1+p+E))\le13R(1+p+E)$. Since $\log L\le h+1$,
\eqref{eq:coupled-deficit} now gives
\[
 (1+\kappa/(13R))\log L\le b/q+2+\kappa+\kappa/(13R).
\]
This also holds for $L\le2$. Passing to the rate gives an upper bound
$13R/(q(13R+\kappa))$, and hence the asserted gap with
$\eta_a=\kappa/(q(13+\kappa))$. Every subclass of full parent rate thus
contains all windows and hence $\mathcal C_a$. Conversely \eqref{eq:coupled-sandwich}
gives that rate for every subclass containing $\mathcal C_a$. This proves
criticality and uniqueness.

\subsection{A new identity in each even degree}

Call a tree coherent if its internal labels match. Fix a root index and
propagate indices downwards by \eqref{eq:coupled-window}. At an $A$ the
child indices are one less than the parent index, at a $C$ both are two
less, and at a $B$ they are one more and unchanged, in that order. Record
the output label and, at each named leaf, the required label and the root
index minus its index. We call this the profile.

The common multilinear identities are spanned by incoherent monomials and
differences of coherent trees with identical profiles. Indeed, given a target
root vector, the leaf inputs on a nonzero basis evaluation are prescribed by
the profile. If they and the target are present, so are all intermediate
vectors. In units assigning weights $2^i,3\cdot2^i$ to $U_i^u,V_i$, every
internal weight is between $2^{l+1}$ and $2^n$ in $W(l,n)$, so the missing
$V_{l-1}$ is never needed. Conversely, fix the root index at zero and supply
the prescribed inputs. The target coefficient is the sum of coefficients in
just that profile. For a multilinear polynomial of degree $D$ the window
$W(-2D-2,2D+2)$ always suffices, since every index changes by at most two
per edge. Thus a multilinear nonidentity of degree $D$ excludes a window
of height $4D+4$ when imposed on the parent, giving a rate drop of at least
$\eta_a/(4D+9)$. The restriction to multilinear tests matters here.
For instance, over $\mathbb F_2$ the product $A_{1,1,1}$ on the windows
gives the same distinction as Example~\ref{ex:finitefield}.

Take $n=2m+2$, $m\ge1$, and use coordinate one throughout. Form a tree $T$
with root $A$ and two arms, each a chain of $m$ successive $C$-vertices.
Each $C$ has a $V$-leaf on the left and continues on the right, ending in
a $U$-leaf. Give all leaves distinct names. Interchange the last $V$-leaf
of one arm with the last $V$-leaf of the other to obtain $T'$. Both have
offset $2m+1$, so $T-T'$ is an identity.

Every coherent tree with this profile already has the same shape. Each of
the $2m$ leaves of type $V$ requires its own $C$ parent. A $B$ would require
another $C$ parent, impossible with only $2m+1$ internal vertices. Hence
exactly $2m$ vertices are $C$ and one is $A$. A root $C$ would have a
$V$-leaf of offset two, absent here. The root is therefore $A$, and the two
terminal $U$ offsets force both arms to have length $m$.

A substitution of a same-profile binomial preserves coherence in both
directions, because the root and all slot labels agree, and it preserves full
profiles by addition of offsets. Consider a move of degree less than $n$.
Its pattern cannot contain both terminal $C$-vertices as internal vertices.
Indeed that would require the root and both entire arms. At least one
terminal sibling pair therefore lies outside the replacement or is carried
intact inside a substituted subtree. The profile forces just two $U$ and
two $V$ leaves at offset $2m+1$, paired at the two terminal vertices.
Preserving one pair preserves the other. Thus no sequence of lower-degree
moves can produce $T'$ from $T$.

The profile description and substitution property meet the hypotheses of
Lemma~\ref{lem:treequot}. Thus truncation at degree $n$ already gives a finite
witness for the lower-degree multilinear identities.

\paragraph{A small witness.}
The following algebra retains only the information needed to distinguish the
two terminal pairs. Use the basis
\[
 g_1,g_2,f_1,f_2,t,z,\qquad e_i^u\quad(1\le i\le m,\ 1\le u\le a)
\]
and precisely the nonzero products
\begin{equation}\label{eq:coupled-small}
 \begin{aligned}
 C_{o,1}(f_r,g_r)&=e_1^o &&(r=1,2),\\
 C_{o,v}(t,e_i^v)&=e_{i+1}^o &&(1\le i<m),\\
 A_{1,u,v}(e_m^u,e_m^v)&=z .
 \end{aligned}
\end{equation}
In $T$ use $f_r,g_r$ at the final pair on arm $r$ and $t$ at all other
$V$-leaves. The result is $z$, whereas $T'$ gives zero.

To verify the lower-degree identities, give $g_1,g_2,z$ label $U^1$,
$e_i^u$ label $U^u$, and $f_1,f_2,t$ label $V$. Incoherent products vanish.
A nonzero basis evaluation of a composite tree is either a single $C$-chain
or one $A$ at the root above two $C$-chains, possibly empty. Indeed no
$B$ is nonzero and $z$ annihilates every product. For a single chain the
number of $V$-leaves equals the number of internal vertices, so any tree of
the same profile is also a single chain. Each $V$-leaf has a distinct offset
and the $U$-leaf is unique. The table gives the same output regardless of
the intermediate coordinates.

In the second case let the arm lengths be $p_1,p_2\le m$. The same counting
argument as for $T$ forces a root $A$ and two chains. Their lengths, up to
interchange, are fixed by the offsets $1+2p_1,1+2p_2$ of the two $U$-leaves.
If the degree is below $n$, at most one arm has length $m$. Such an arm, if
present, has the unique $V$ and $U$ inputs at offset $2m+1$, so its matched
pair $f_r,g_r$ remains together. All other $V$ inputs are $t$. Each shorter
arm of length $p_i<m$ starts from $e_{m-p_i}^v$ with its prescribed
coordinate $v$, as determined by the terminal offset and label. Thus both chains still supply the required
coordinates at level $m$, and the root returns $z$. This proves equality on
all basis inputs for same-profile terms of lower degree, since the argument
applies in either direction whenever one term is nonzero.

Hence \eqref{eq:coupled-small} gives a witness of dimension $am+6$ for
essentiality. By Lemma~\ref{lem:lift} this same witness satisfies all
lower-degree polynomial identities of the core. This completes the proof of
Theorem~\ref{th:coupled}.

\begin{remark}
The restriction $a\ge2$ matters for the rate gap in this construction. At $a=1$, suppress the
subscripts and set the $B$-product identically zero. With basis $t,e_0,\ldots,e_{2s}$
use only $A(e_{2i},e_{2i})=e_{2i+1}$ and $C(t,e_{2i+1})=e_{2i+2}$ for $0\le i<s$.
Both sides of \eqref{eq:coupled-gate} vanish, and all parent rules hold.
From $t,e_0$ the excess is $2s$ and the length is $2^{s+1}-1$ by the grading
starting both generators at degree one. Indeed the even-indexed degrees
satisfy $d_0=1$ and $d_{2i+2}=2d_{2i}+1$. Thus the subclass of $\mathcal P_1$
defined by $B(x,y)=0$ excludes $W(0,2)$ yet has rate at least $1/2$.
The claimed strict drop below $1/q$ would fail at this endpoint.
\end{remark}

\section{A finitely based core at the same rate}\label{sec:plain}

The auxiliary lines in Section~\ref{sec:coupled} affect which identities are
necessary. We finish by replacing them with one more coordinate at each
main level. This preserves the rate and permits a basis through degree four.

\begin{theorem}\label{th:plain}
For any integer $q\ge1$, consider the coordinate chains with basis
$U_i^u$ for $0\le i\le H$, $1\le u\le q$, and table
\[
       A_{o,u,v}(U_i^u,U_i^v)=U_{i+1}^o\qquad(0\le i<H).
\]
Over any field their generated multilinear class $\mathcal D_q$ is critical,
has a finite basis of degree at most four, and satisfies
\[
       \Lambda_{\mathcal D_q}(k+B,k)=2^{\lceil B/q\rceil}\qquad(k\ge1,\ B\ge0).
\]
\end{theorem}
\begin{proof}
Impose the mismatch, matched coordinate change and symmetry rules of
Section~\ref{sec:coupled} for $A$ alone, now with $q$ coordinates.
Add the identities
\begin{align*}
 &A_{o,u,v}(A_{u,b,c}(x,y),A_{v,d,e}(z,t))\\
 &\hspace{16mm}=A_{o,u,v}(A_{u,b,d}(x,z),A_{v,c,e}(y,t)).
\end{align*}
On chain basis inputs either side requires all four inputs at one level,
with their indicated coordinates, and returns coordinate $o$ two levels
higher when present. The rules hold in the chains.

For coherent terms the profile consists of the root coordinate and each
named leaf's ordinary depth and required coordinate. An output at level $j$
forces all leaf levels by subtracting their depths from $j$. Conversely these
levels and coordinates suffice when the inputs and output are present.
Testing each profile in a long enough chain gives precisely the coefficient
sum criterion of Lemma~\ref{lem:fibprofile}. Normalize all internal edges
to coordinate one by matched changes. As in Lemma~\ref{lem:perm}, permutations
of subtrees at a given depth are possible, now carrying the slot coordinates
with them. The displayed rule effects the required exchange between two
parents. This aligns shapes and leaf names from the root downwards. Matched
internal coordinates remain one, so the aligned terms coincide. This proves
the basis assertion.

In a nonzero word of top degree $L>1$ in the associated grading, follow
children of larger degree as before. Write $1=b_0<\cdots<b_h=L$ for the
path degrees from the leaf upwards. At each $b_j$, $1\le j<h$, the $q$
output coordinates give independent vectors, as tested by the parent.
Consequently the actual excess satisfies $b\ge q(h-1)+1$, while $L\le2^h$.
For $B\ge1$ start with $U_0^1$ in a chain of height $\lceil B/q\rceil$,
retain the generated subalgebra and quotient its last level to one line.
The homogeneity of the table gives length $2^{\lceil B/q\rceil}$ at excess
$q(\lceil B/q\rceil-1)+1$. Zero-product generators handle arbitrary $k$,
and $B=0$ is immediate.

Finally suppose a subclass retains rate $1/q$. Choose graded models as above,
with $B\to\infty$ and $\log L=B/q+o(B)$. Then $h=B/q+o(B)$ and
$E=b-q(h-1)-1=o(B)$. Since $h-\log L=o(B)$, only $o(B)$ ratios
$b_j/b_{j-1}$ are below $5/3$. If two successive ratios are at least
$5/3$ and the second is strictly below two, its sibling has degree strictly
between $b_{j-2}$ and $b_{j-1}$ as in Section~\ref{sec:coupled}. Distinct
such steps cost distinct surplus dimensions. Thus only $o(B)$ steps fail
to double. At most $2E$ interior transitions have an endpoint of dimension
above $q$, and at most $E$ have an occupied intervening degree. Removing
these exceptions and the boundary leaves arbitrarily long runs of exact
doublings with full coordinate bases and empty gaps.

On a run, expand each sibling in the coordinate basis of its level.
The requested coordinate has a nonzero coefficient $\lambda_j$.
Exactly as in the recovery of a window, the matched changes give
$v_{j+1,o}=\lambda_j A_{o,u,v}(v_{j,u},v_{j,v})$. Rescaling by
$c_{j+1}=c_j^2/\lambda_j$ normalizes all these products. Distinct retained
degrees cannot sum to a retained degree, and the intervening components are
zero. Truncating above the run gives the entire coordinate chain as a
subalgebra. The subclass contains chains of every height and therefore
equals $\mathcal D_q$.
\end{proof}

For $q\ge3$ this theorem and Theorem~\ref{th:coupled} prove
Theorem~\ref{th:main}\textup{(iii)}. If desired, both examples can be placed
in a common signature by imposing zero identities on the unused products.
This preserves the generated subspaces and lengths. Conversely, setting unused products to zero in any basis in the larger signature
gives a basis in the original one.

For example, at $q=3$ the window construction uses two coordinates at each main
level and an auxiliary line between levels. The coordinate chain uses three
coordinates at each level. At excess $3(h-1)+1$ both constructions exhibit
length $2^h$ with one generator. Only the second construction has a finite
basis for its critical class. This comparison uses the lower bound for the
windows and makes no claim of equality of the two maxima.

The distinction concerns the information retained by a growth measurement.
At rate one over a finite field, a bounded list detects a periodic language
inside the parent, and the phase calculation supplies its basis. At rates $1/q$ with $q\ge3$, the same dimension cost per doubling is compatible with either basis behavior. In the Fibonacci example even all finite-budget extrema agree
while the required degrees keep increasing. These results do not decide whether
a finitely based critical class exists at $\log\ph$, or whether the rate-one
existence assertion extends to arbitrary infinite fields.

\pdfbookmark[1]{Funding and AI use declaration}{declarations}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\clearpage
\pdfbookmark[1]{References}{bibliography}
\renewcommand{\bibfont}{\normalsize\raggedright}\setlength{\bibsep}{6pt}


\begin{thebibliography}{99}

\bibitem{GZ}
A. Giambruno and M. Zaicev, \emph{Minimal varieties of algebras of exponential growth},
Adv. Math. \textbf{174} (2003), 310--323.
\doi{10.1016/S0001-8708(02)00047-6}.

\bibitem{GK20}
A. E. Guterman and D. K. Kudryavtsev, \emph{Upper bounds for the length of non-associative
algebras}, J. Algebra \textbf{544} (2020), 483--497.
\doi{10.1016/j.jalgebra.2019.10.030}.

\bibitem{GK21}
A. E. Guterman and D. K. Kudryavtsev, \emph{Length function and characteristic sequences
of quadratic algebras}, J. Algebra \textbf{579} (2021), 428--455.
\doi{10.1016/j.jalgebra.2021.04.001}.

\bibitem{Kelly}
D. Kelly, \emph{Medial groupoid varieties defined by infinite cyclic groups},
Algebra Universalis \textbf{61} (2009), 227--246.
\doi{10.1007/s00012-009-0016-0}.

\bibitem{Li1}
Y. Li, \emph{Foundations of Structural Generation: Length Profiles,
Quotient Bounds and Exponential Growth Rates}, preprint, 2026.
\href{https://hexagonmath.org/2612.09237v1}{Hexagon 2612.09237v1}.

\bibitem{Li2}
Y. Li, \emph{Growth Laws and the Existence of Critical Cores in
Algebraic Generation}, preprint, 2026.
\href{https://hexagonmath.org/2612.09241v1}{Hexagon 2612.09241v1}.

\bibitem{Li4}
Y. Li, \emph{Rigidity and Representations of Critical Cores in Algebraic Generation},
preprint, 2026.
\href{https://hexagonmath.org/2612.09253v1}{Hexagon 2612.09253v1}.

\bibitem{LM}
D. Lind and B. Marcus, \emph{An Introduction to Symbolic Dynamics and Coding},
2nd ed., Cambridge University Press, 2021.
\doi{10.1017/9781108899727}.

\bibitem{PV}
J. D. Phillips and P. Vojt\v{e}chovsk\'y,
\emph{Linear groupoids and the associated wreath products},
J. Symbolic Comput. \textbf{40} (2005), 1106--1125.
\doi{10.1016/j.jsc.2005.02.003}.

\bibitem{Sz}
\'A. Szendrei, \emph{Nonfinitely based finite groupoids generating minimal varieties},
Acta Sci. Math. (Szeged) \textbf{57} (1993), 593--600.
\href{https://acta.hu/download.phtml?id=2200}{Journal text}.

\end{thebibliography}
\end{document}